\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\D}{\Delta}
\title{A common factor below two for terminal spanning trees in the Manhattan plane}
\author{Daniel Cahill}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A single terminal tree can simultaneously approximate minimum total length
and minimum source radius within $799/400$. We refine the charge for a
height partition by accounting for the path to a first cut. When this
saving is too small relative to total length, we group component roots
in 64 cells and pay for one source edge per occupied cell. Both
constructions take linear time given a rooted minimum spanning tree.
\end{abstract}

\section{Problem and result}
Let $V$ be a nonempty finite subset of $\mathbb Z^2$ with source $r\in V$.
Each terminal pair is available at its Manhattan distance $d$.
Write $L(T)$ for the sum of edge lengths and $R(T)$ for the maximum
length of a path in $T$ from $r$ to a terminal. In this complete graph
a minimum spanning tree (MST) attains the least length $M$, and the
star attains the least radius $\D=\max_{x\in V}d(r,x)$ by the triangle
inequality. Edge costs add even if geometric realizations overlap.
Only terminals may be vertices.

\begin{theorem}\label{main}
There is a polynomial-time construction of one spanning tree $A$ with
\[
 L(A)\le \tfrac{799}{400}M,\qquad R(A)\le \tfrac{799}{400}\D.
\]
\end{theorem}
This answers the planar one-tree question following Theorem 4.2
of Zhu~\cite{zhu}. It leaves the optimal constant undetermined.
There is no per-sink stretch requirement. The same proof works with
real coordinates in the exact arithmetic model. We return the empty
edge set for a singleton and henceforth assume $\D>0$.

\section{Height partition and the first cut}
Root an MST at $r$. Following Zhu's Algorithm 1, process children before
parents. Each vertex $v$ passes up the component still attached to it,
of height $h_v$ measured from $v$. Starting with zero at each vertex,
keep an edge from $u$ to its child $v$ of length $e_v$ when
$e_v+h_v\le H$, updating $h_u$ to the maximum of its previous value
and this sum. Otherwise delete the edge and close the component at $v$.
Let $k$ count cuts, $W$ be the retained length in the component of $r$,
and $W_v$ the retained length in each closed component.

Every component has height at most $H$ by induction. The partition
accounts for every edge once, so for $H>0$,
\begin{equation}\label{count}
 kH\le \sum_{v\ {\rm cut}}(e_v+W_v)=M-W,
\end{equation}
since $W_v\ge h_v$. Connecting each cut root directly to $r$ forms
a tree $A_H$ of radius at most $\D+H$. Its excess length is
$\sum_v(d(r,v)-e_v)\le k\D$. Thus $(L(A_H)-M)H\le M\D$,
recovering Zhu's factor two at $H=\D$.

\begin{lemma}\label{first}
If $0<H\le\D$ and $k>0$, then
$L(A_H)-M\le M\D/H-\D$.
\end{lemma}
\begin{proof}
Choose a cut child $v$ of minimum combinatorial depth in the original
tree. Its parent $u$ is still connected to $r$ in the root component,
so $d(r,v)-e_v\le d(r,u)\le W$. Charge every other cut at most $\D$.
Using \eqref{count} gives
\[
 L(A_H)-M\le W+(k-1)\D
 \le M\D/H-\D + W(1-\D/H).
\]
The last term is nonpositive. This selection concerns depth in the
original tree and does not depend on which cut was processed first.
\end{proof}

\section{Proof of Theorem \ref{main}}
\paragraph{When $M\le128\D$.}
Take $H=399\D/400$ and use direct connections.
The radius is at most $799\D/400$. With no cuts the length is $M$.
Otherwise Lemma~\ref{first} gives
\[
 \frac{L(A_H)-M}{M}\le\frac{400}{399}-\frac1{128}
 =\frac{50801}{51072}<\frac{399}{400}.
\]

\paragraph{When $M>128\D$.}
Start afresh with $H=7\D/10$. Translate $r$ to the origin and use
coordinates $(s,t)=(x+y,x-y)$. The identity
$\max(|a+b|,|a-b|)=|a|+|b|$ converts the metric to maximum distance
in these coordinates. All terminals lie in $[-\D,\D]^2$.
Divide each axis into eight intervals of length $\D/4$, assigning
shared boundaries to the interval on the left. Each of the 64 cells
has diameter at most $\D/4$.

Group only the $k$ closed component roots by cell. In each occupied
cell choose one such root $p$, add $rp$, and join each other root
in the cell directly to $p$. All endpoints are terminals. Contracting
the retained components gives a tree of depth at most two, so the
uncontracted graph is a spanning tree. The incoming and outgoing
edges at a representative use the very same vertex. Thus a source path
uses at most $\D+\D/4$ before its final retained component, and
\[
 R(A)\le(1+1/4+7/10)\D=39\D/20.
\]
Ignoring all deleted lengths and allowing a local edge even for each
representative gives, by \eqref{count},
\[
 L(A)-M\le64\D+k\D/4
 \le64\D+5M/14<6M/7<399M/400.
\]
This completes the proof. A dense implementation of Prim's algorithm
takes $O(|V|^2)$ distance operations. Postorder traversal, cell assignment
and reconnection take $O(|V|)$ time. Fixed rational comparisons can
be cleared of denominators, with polynomial bit complexity.

\section{Why the arbitrary-metric obstruction survives}
We recall Zhu's Appendix B, Theorem B.4~\cite{zhu}. Take integers
$q\ge2$ and $m\ge1$. Use a unit trunk of $2q+1$ edges from the source
to a junction with $m$ disjoint unit-edge arms, each of $q+1$ edges.
Add length-$q$ edges from the source to every other vertex and take
the shortest-path metric on all vertices. Then $\D=q$ and
$M=2q+1+m(q+1)$ by the unit tree and the minimum positive distance.

Expand any metric tree into shortest paths, take their union and extract
a source shortest-path tree. Both objectives can only decrease.
At radius at most $2q$ each tip needs an initial $q$-edge landing on
its own arm beyond the junction. The unit route costs $3q+2$ and
landing elsewhere costs at least $q+(q+1)$. Simple source paths
cannot use a second source edge. Thus length is at least $M+m(q-1)$.
The ratio tends to $2q/(q+1)$ as $m$ grows, then to two as $q$ grows.
Larger radii already violate every proposed factor below two.
Distinct tips have distance $2q$, so for $m>64$ they cannot occupy
the planar cells above. This is precisely where metric-only reasoning
ceases to suffice.

\paragraph{Verification and disclosure.}
The accompanying Lean 4 proof formalizes the integer theorem using
rooted trees built by joining disjoint vertex lists, with permutations
allowed. Distinctness of the final list enforces disjointness throughout.
The universal statement minimizes length over these trees internally.
The complexity discussion, real extension and historical lower bound are
ordinary mathematical arguments. Daniel Cahill directed the research. AI assistance (OpenAI Codex) developed the mathematical argument, manuscript, formalization and test programs, and ran the computational checks. The paper has not yet been independently peer reviewed.
The author must personally assess the proof before submission. No claim of publication priority is implied.

\end{document}